\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An imaginary quadratic field of 3-rank at least 9 and the FrontierMath open problem on large l-rank}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\dual}{\hat\varphi}

\title{An imaginary quadratic field of \(3\)-rank at least \(9\)\\
and the FrontierMath open problem on large \(\ell\)-rank}
\author{Qiyuan Gu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We show that the class group of the imaginary quadratic field
\(K=\mathbb{Q}(\sqrt{-D})\) of discriminant \(-D\), where
\[
 D=378299145286766059274522169812658966292=2^2\cdot401\cdot1201\cdot p
\]
with \(p\) prime, contains a subgroup isomorphic to \((\mathbb{Z}/3\mathbb{Z})^9\).
We exhibit nine independent classes of order \(3\) as reduced binary
quadratic forms; the verification is a finite computation and uses no
unproved hypothesis. The largest \(3\)-rank previously known for a
quadratic field was \(8\), due to Elkies. By Scholz's reflection theorem,
the real quadratic field of discriminant \(3D\) has \(3\)-rank at least
\(8\); the previous record for real quadratic fields was \(7\). This gives
a certificate for the pair \((\ell,r)=(3,9)\) of the FrontierMath open
problem ``Large \(\ell\)-Rank in Class Groups of Imaginary Quadratic
Fields''. The field \(K\) is attached to the Mordell curve \(y^2=x^3-D\),
on which Samuel Li found \(18\) independent rational points in October
2026. We prove that the rank of this curve is at most \(1\) plus the sum
of the \(3\)-ranks of the two fields, and that nine of Li's points give
nine independent classes of order \(3\) in the class group of \(K\).
Under the generalized Riemann hypothesis, the \(3\)-rank of \(K\) is
exactly \(9\) and the rank of the curve is exactly \(18\).
\end{abstract}

\section{Introduction}

For a number field \(F\) we write \(\Cl(F)\) for its ideal class group and
\(r_3(F)=\dim_{\mathbb{F}_3}\Cl(F)[3]\) for the \(3\)-rank of \(\Cl(F)\).

The quadratic fields with the largest known \(3\)-ranks come from Mordell
curves
\[
 E_k\colon\ y^2=x^3+k
\]
of large rank. The curve \(E_k\) is \(3\)-isogenous to \(E_{-27k}\), and
descent via these isogenies bounds the rank of \(E_k(\Q)\) in terms of
the \(3\)-ranks of \(\Q(\sqrt{k})\) and of its mirror field
\(\Q(\sqrt{-3k})\). Quer~\cite{Quer} exhibited three imaginary quadratic
fields of \(3\)-rank \(6\) together with Mordell curves of rank \(12\).
Elkies found an imaginary quadratic field of \(3\)-rank \(7\) in
2009~\cite{Elkies09} and one of \(3\)-rank \(8\) in 2016~\cite{Elkies16},
again from Mordell curves of large rank. In \cite{Elkies25} he
proved unconditionally that the latter field, of discriminant
\(-217541503961543485618350976479\), has class group
\((\Z/2\Z)^2\times(\Z/3\Z)^8\times\Z/77681\Z\times\Z/139939\Z\), and that
its mirror field has \(3\)-rank \(7\). These were the largest \(3\)-ranks
known for imaginary and for real quadratic fields
\cite[Section~0]{Elkies25}.

The entry ``Large \(\ell\)-Rank in Class Groups of Imaginary Quadratic
Fields'' of \emph{FrontierMath: Open Problems} \cite{Epoch} asks for
imaginary quadratic fields \(\Q(\sqrt{-D})\) whose class group has
\(\ell\)-rank at least \(r\), for a list of pairs \((\ell,r)\) for which
no such field was known; for \(\ell=3\) the list is \(r=9,\dots,16\). A
solution for a pair \((\ell,r)\) consists of \(D\) and of \(r\)
independent classes of order \(\ell\), given as binary quadratic forms of
discriminant \(-D\). We give such a solution for \((\ell,r)=(3,9)\).

Throughout the paper,
\begin{equation}\label{eq:D}
 \begin{aligned}
 p&=196375809688292829164869970064773,\qquad m=401\cdot1201\cdot p,\\
 D&=4m=378299145286766059274522169812658966292.
 \end{aligned}
\end{equation}
The integer \(p\) is prime, and \(m\) is squarefree with
\(m\equiv1\pmod4\) and \(m\equiv1\pmod3\). Hence \(-D\) is the
discriminant of \(K=\Q(\sqrt{-m})\), and
\(3D=1134897435860298177823566509437976898876\) is the discriminant of
its mirror field \(K'=\Q(\sqrt{3m})\).

\begin{theorem}\label{thm:main}
The nine binary quadratic forms \(f_1,\dots,f_9\) of discriminant \(-D\)
listed in Table~\ref{tab:cert} represent classes of order \(3\) in
\(\Cl(K)\), and these classes generate a subgroup isomorphic to
\((\Z/3\Z)^9\). In particular, \(r_3(K)\ge9\).
\end{theorem}

The proof, in Section~\ref{sec:cert}, is a finite computation with
reduced forms. Scholz's reflection theorem \cite{Scholz} then gives a
real quadratic field whose \(3\)-rank exceeds the previous record.

\begin{corollary}\label{cor:real}
The class group of the real quadratic field \(K'=\Q(\sqrt{3m})\) has
\(3\)-rank at least \(8\).
\end{corollary}

The field \(K\) is \(\Q(\sqrt{k})\) for \(k=-D\). The Mordell curves
\[
 E_{-D}\colon\ y^2=x^3-D,\qquad E_{27D}\colon\ y^2=x^3+27D
\]
are the curves \#5643 and \#5641 of the Elliptic Curve Rank Leaderboard
\cite{ICARM}, submitted by Samuel Li on 24~October 2026 with \(18\)
independent rational points each; see also \cite{LiMO}. They were found
as specializations of a family of Mordell curves of rank \(4\) over
\(\Q(T)\) described in the commentary of curve \#5569 of \cite{ICARM}.
The previous record for the rank of a Mordell curve was \(17\)
\cite[Section~4.2]{Elkies25}.

Elkies's descent bound \cite[Proposition~2]{Elkies25},
\[
 \rk E_{16D'}(\Q)\le1+r_3\bigl(\Q(\sqrt{D'})\bigr)
 +r_3\bigl(\Q(\sqrt{-3D'})\bigr),
\]
is stated for squarefree integers \(D'\ne1\) with \(D'\equiv1\pmod4\) and
\(3\nmid D'\); the curves \(E_{16D'}\) have good reduction at \(2\). The curve
\(E_{-D}=E_{-4m}\) has bad reduction at \(2\) and is not of this form. We
show that the same bound holds for it.

\begin{theorem}\label{thm:descent}
Let \(m\) be a squarefree positive integer with \(m\equiv1\pmod4\) and
\(3\nmid m\). Then
\[
 \rk E_{-4m}(\Q)\le1+r_3\bigl(\Q(\sqrt{-m})\bigr)
 +r_3\bigl(\Q(\sqrt{3m})\bigr).
\]
\end{theorem}

For \(m\) as in \eqref{eq:D}, Theorem~\ref{thm:descent}, Li's \(18\)
points and Scholz's theorem give a second proof that \(r_3(K)\ge9\) and
\(r_3(K')\ge8\). This proof depends on the independence of the \(18\)
points, whereas the proof of Theorem~\ref{thm:main} in
Section~\ref{sec:cert} does not involve the curve. The descent also
produces classes of order \(3\) directly from rational points: if
\(P=(X/d^2,Y/d^3)\) is a point of \(E_{-D}(\Q)\) in lowest terms, then
the principal ideal \((Y+d^3\sqrt{-D})\) of \(K\) is the cube of an ideal
\(\fa_P\) of norm \(X\) (Proposition~\ref{prop:points}). For nine of Li's
points, eight of which are integral, the classes of the ideals \(\fa_P\)
are independent, and they generate the same subgroup of \(\Cl(K)\) as
\(f_1,\dots,f_9\) (Table~\ref{tab:points}).

In the other direction, an upper bound for the two \(3\)-ranks bounds the
rank of the curve.

\begin{corollary}\label{cor:grh}
Assume the generalized Riemann hypothesis. Then \(r_3(K)=9\),
\(r_3(K')=8\), and the curves \(E_{-D}\) and \(E_{27D}\) have rank
exactly \(18\) over \(\Q\).
\end{corollary}

The field \(K\) and the bound \(r_3(K)\ge9\) were first announced on
1~December 2026 \cite{Announcement}.

\section{The nine classes of order \texorpdfstring{\(3\)}{3}}\label{sec:cert}

We write \((a,b,c)\) for the binary quadratic form \(ax^2+bxy+cy^2\), of
discriminant \(b^2-4ac\). Since \(-D\) is a fundamental discriminant, the
proper equivalence classes of primitive positive definite forms of
discriminant \(-D\) form, under composition, a group isomorphic to
\(\Cl(K)\) \cite[Chapter~5]{Cohen}. A primitive positive definite form
\((a,b,c)\) is \emph{reduced} if \(|b|\le a\le c\), and \(b\ge0\) whenever
\(|b|=a\) or \(a=c\). Every class contains exactly one reduced form, so
two forms are equivalent if and only if they have the same reduced form.
The reduced form of the principal class is \((1,0,m)\).

\begin{table}[ht]
\centering
\small
\[
\begin{array}{c|rrr}
i & a_i & b_i & c_i\\ \hline
1 & 3438840095223238222 & -2137029132045481094 & 27833951870123428481 \\
2 & 4533355509753942878 & 512034498715170802 & 20876441512260073333 \\
3 & 3947259570567348317 & 2224331228864408116 & 24272966335944724861 \\
4 & 5902844005694117102 & -3158560150629505466 & 16444431156293672881 \\
5 & 1078946488733950742 & -244650382726081834 & 87668620049105781661 \\
6 & 8996728632257655857 & 4793410373925379734 & 11150606645532571166 \\
7 & 6080259579201778094 & 3355595380517291602 & 16017373952957807821 \\
8 & 489943774046904221 & 76765684134896490 & 193034924769148177238 \\
9 & 461523792209211037 & 97806519496116802 & 204923731879099299902 \\
\end{array}
\]
\caption{The forms \(f_i=(a_i,b_i,c_i)\) of discriminant \(-D\).}
\label{tab:cert}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The following facts are verified by exact integer arithmetic.
\begin{enumerate}
\item The integers \(401\), \(1201\) and \(p\) are distinct primes,
 \(D=4\cdot401\cdot1201\cdot p\), and \(401\cdot1201\cdot p\equiv1\pmod4\).
 Hence \(-D\) is a fundamental discriminant.
\item For \(1\le i\le9\), we have \(a_i>0\), \(b_i^2-4a_ic_i=-D\) and
 \(\gcd(a_i,b_i,c_i)=1\); the form \(f_i\) is reduced and different from
 \((1,0,m)\); and the reduced form of \(f_i^3\) is \((1,0,m)\).
\item The reduced forms of the \(3^9=19683\) products
 \(f_1^{e_1}\cdots f_9^{e_9}\), \(e_i\in\{0,1,2\}\), are pairwise
 distinct.
\end{enumerate}
By (2), each \(f_i\) has order exactly \(3\) in \(\Cl(K)\), and by (3)
the classes of \(f_1,\dots,f_9\) generate a subgroup of order \(3^9\) and
exponent \(3\).

The primality of \(p\) was proved with PARI/GP \cite{PARI}. Statements
(1)--(3) were checked by two independent programs: one uses the
arithmetic of binary quadratic forms of PARI/GP~2.19.1, and the other is
written in Python and implements reduction and composition
\cite[Algorithm~5.4.7]{Cohen} with integer arithmetic only.
\end{proof}

In the format of \cite{Epoch}, the certificate is the line
\(3|9|D|f_1|\cdots|f_9\), where \(D\) is written in decimal and each
\(f_i\) as \(a_i,b_i,c_i\).

\begin{proof}[Proof of Corollary~\ref{cor:real}]
Let \(d>1\) be a squarefree integer. By Scholz's reflection theorem
\cite{Scholz},
\begin{equation}\label{eq:scholz}
 r_3\bigl(\Q(\sqrt{d})\bigr)\le r_3\bigl(\Q(\sqrt{-3d})\bigr)
 \le r_3\bigl(\Q(\sqrt{d})\bigr)+1.
\end{equation}
For \(d=3m\) we have \(\Q(\sqrt{-3d})=\Q(\sqrt{-m})=K\), so
\(r_3(K')\ge r_3(K)-1\ge8\) by Theorem~\ref{thm:main}.
\end{proof}

\section{The Mordell curves \texorpdfstring{\(E_{-D}\)}{E(-D)} and
\texorpdfstring{\(E_{27D}\)}{E(27D)}}\label{sec:curve}

\subsection{Descent via the \texorpdfstring{\(3\)}{3}-isogeny}

Let \(k\) be a nonzero integer. The curve \(E_k\) has the \(3\)-isogeny
\(\varphi_k\colon E_k\to E_{-27k}\) with kernel
\(\{O,(0,\pm\sqrt{k})\}\). Since \(E_{729k}\cong E_k\), the isogeny
\(\varphi_{-27k}\) gives the dual isogeny
\(\dual_k\colon E_{-27k}\to E_k\), and \(\dual_k\circ\varphi_k\) is
multiplication by \(3\) on \(E_k\) \cite[Section~1.1]{Elkies25}.

Suppose that \(k\) is not a square, and put \(F_k=\Q(\sqrt{k})\). On
\(E_k\) we have \(x^3=(y+\sqrt{k})(y-\sqrt{k})\), and the function
\(y+\sqrt{k}\) has divisor \(3(T)-3(O)\), where \(T=(0,-\sqrt{k})\)
generates the kernel of \(\varphi_k\). As in
\cite[Section~2.1]{Elkies25}, where the case \(k=16D'\) is written out,
the map
\begin{equation}\label{eq:delta}
 \delta_k\colon E_k(\Q)\to F_k^\times/(F_k^\times)^3,\qquad
 (x,y)\mapsto(y+\sqrt{k})\,(F_k^\times)^3,
\end{equation}
with \(\delta_k(O)=1\), is a homomorphism with kernel
\(\dual_k(E_{-27k}(\Q))\).

For a number field \(F\), let \(S(F)\) be the subgroup of
\(F^\times/(F^\times)^3\) consisting of the classes of the elements \(a\)
such that \(3\mid v_\fq(a)\) for every prime \(\fq\) of \(F\). If
\((a)=\fa^3\), then \(a\mapsto[\fa]\) defines a surjective homomorphism
\(S(F)\to\Cl(F)[3]\) with kernel \(\OO_F^\times/(\OO_F^\times)^3\).
Therefore
\begin{equation}\label{eq:SF}
 \dim_{\mathbb{F}_3}S(F)=r_3(F)
 +\dim_{\mathbb{F}_3}\OO_F^\times/(\OO_F^\times)^3.
\end{equation}

\begin{lemma}\label{lem:local}
Let \(m\) be a squarefree positive integer with \(m\equiv1\pmod4\) and
\(3\nmid m\), and let \(k=-4m\). Then the image of \(\delta_k\) is
contained in \(S(\Q(\sqrt{-m}))\), and the image of \(\delta_{-27k}\) is
contained in \(S(\Q(\sqrt{3m}))\).
\end{lemma}

\begin{proof}
Put \(\omega=\sqrt{-m}\) and \(F=\Q(\omega)\). Since \(-m\equiv3\pmod4\),
the ring of integers of \(F\) is \(\Z[\omega]\), and \(2\) is ramified in
\(F\). Let \((x,y)\in E_k(\Q)\), and write \(x=X/d^2\), \(y=Y/d^3\) in
lowest terms with \(d>0\). Then
\begin{equation}\label{eq:factor}
 X^3=Y^2+4md^6=\beta\bar\beta,\qquad\beta=Y+2d^3\omega,
\end{equation}
and \(\delta_k(x,y)\) is the class of \(\beta\), because
\(y+\sqrt{k}=\beta/d^3\). Let \(\fq\) be a prime of \(F\) above the
rational prime \(q\). We show that \(3\mid v_\fq(\beta)\).

Suppose first that \(q\nmid2m\). If \(\fq\) divides both \(\beta\) and
\(\bar\beta\), it divides \(\beta-\bar\beta=4d^3\omega\), hence \(d\),
hence \(Y\), which contradicts \(\gcd(Y,d)=1\). So
\(v_\fq(\beta)v_\fq(\bar\beta)=0\), and \eqref{eq:factor} gives
\(3\mid v_\fq(\beta)\).

Suppose that \(q\mid m\). Then \(\fq\) divides \(\omega\). If \(\fq\)
divides \(\beta\), then \(q\mid Y\), so \(q\mid X\) and
\(q^2\mid X^3-Y^2=4md^6\). As \(q\) is odd and, since \(q\mid X\), prime to \(d\), this
gives \(q^2\mid m\), a contradiction. So \(v_\fq(\beta)=0\).

Suppose finally that \(q=2\), so that \(\fq^2=(2)\) and
\(v_\fq(\alpha)=v_2(N\alpha)\) for \(\alpha\in\Z[\omega]\). If \(Y\) is
odd, then \(N\beta=X^3\) is odd and \(v_\fq(\beta)=0\). If \(Y\) is even,
then \(X\) is even and \(d\) is odd. Write \(Y=2Y_1\). Since
\(8\mid X^3=4(Y_1^2+md^6)\), the integer \(Y_1\) is odd, and then
\(Y_1^2+md^6\equiv1+m\equiv2\pmod4\). As \(\beta=2(Y_1+d^3\omega)\) and
\(N(Y_1+d^3\omega)=Y_1^2+md^6\), we get \(v_\fq(\beta)=2+1=3\). This
proves the first assertion.

For the second, put \(\omega'=\sqrt{3m}\) and \(F'=\Q(\omega')\). Since
\(3m\equiv3\pmod4\), the ring of integers of \(F'\) is \(\Z[\omega']\),
and \(2\) and \(3\) are ramified in \(F'\). Let
\((x,y)=(X/d^2,Y/d^3)\in E_{108m}(\Q)\) in lowest terms. Then
\[
 X^3=Y^2-108md^6=\beta\bar\beta,\qquad\beta=Y+6d^3\omega',
\]
and \(\delta_{-27k}(x,y)\) is the class of \(\beta\). Let \(\fq\) be a
prime of \(F'\) above \(q\). If \(q\nmid6m\), or if \(q\mid m\), the
arguments above apply, with \(\beta-\bar\beta=12d^3\omega'\) and
\(X^3-Y^2=-108md^6\).

Let \(q=3\), so that \(\fq^2=(3)\) and \(v_\fq(\omega')=1\). If
\(3\nmid Y\), then \(v_\fq(\beta)=0\). If \(3\mid Y\), then \(3\mid X\)
and \(3\nmid d\); as \(27\) divides \(X^3+108md^6=Y^2\), we get
\(9\mid Y\). Then \(v_\fq(Y)\ge4\) and \(v_\fq(6d^3\omega')=3\), so
\(v_\fq(\beta)=3\).

Let \(q=2\), so that \(\fq^2=(2)\). If \(Y\) is odd, then
\(v_\fq(\beta)=0\). If \(Y=2Y_1\) is even, then \(X\) is even, \(d\) is
odd, and \(8\mid X^3=4(Y_1^2-27md^6)\) shows that \(Y_1\) is odd; then
\(Y_1^2-27md^6\equiv1-27m\equiv2\pmod4\). As
\(\beta=2(Y_1+3d^3\omega')\), we get \(v_\fq(\beta)=3\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:descent}]
Let \(k=-4m\), \(E=E_k\) and \(E'=E_{-27k}=E_{108m}\), and write
\(\varphi=\varphi_k\), \(\dual=\dual_k\). Neither \(k\) nor \(-27k\) is a
square. The points of order \(3\) of \(E\) are the points with
\(x(x^3+4k)=0\); none of them is rational, because \(k\) is not a square
and \(-4k=16m\) is not a cube. Hence \([E(\Q):3E(\Q)]=3^r\), where
\(r=\rk E(\Q)\). Since \(\dual\circ\varphi=3\) and the kernel of
\(\dual\) contains no rational point other than \(O\), the map \(\dual\)
induces an isomorphism from \(E'(\Q)/\varphi(E(\Q))\) onto
\(\dual(E'(\Q))/3E(\Q)\). Therefore
\[
 3^r=[E(\Q):\dual(E'(\Q))]\cdot[E'(\Q):\varphi(E(\Q))]
 =|\delta_k(E(\Q))|\cdot|\delta_{-27k}(E'(\Q))|,
\]
and by Lemma~\ref{lem:local},
\(r\le\dim S(\Q(\sqrt{-m}))+\dim S(\Q(\sqrt{3m}))\). The unit group of
\(\Q(\sqrt{-m})\) has order \(2\) or \(4\), and the unit group of
\(\Q(\sqrt{3m})\) has rank \(1\). By \eqref{eq:SF}, the two dimensions
are \(r_3(\Q(\sqrt{-m}))\) and \(r_3(\Q(\sqrt{3m}))+1\).
\end{proof}

\subsection{Ideal classes from rational points}

\begin{proposition}\label{prop:points}
Let \(m\) be as in Theorem~\ref{thm:descent}, let \(F=\Q(\sqrt{-m})\)
and \(\omega=\sqrt{-m}\), and let \(P=(X/d^2,Y/d^3)\) be a point of
\(E_{-4m}(\Q)\) in lowest terms, with \(d>0\).
\begin{enumerate}
\item There is a unique ideal \(\fa_P\) of \(\Z[\omega]\) such that
 \(\fa_P^3=(Y+2d^3\omega)\). Its norm is \(X\), and
 \[
  \fa_P=X\Z+(u+\omega)\Z,
 \]
 where \(u\) is the unique residue modulo \(X\) such that
 \(2d^3u\equiv Y\) and \(u^2\equiv-m\pmod X\).
\item The map \(P\mapsto[\fa_P]\), \(O\mapsto1\), is a homomorphism from
 \(E_{-4m}(\Q)\) to \(\Cl(F)[3]\), and its kernel is
 \(\dual_{-4m}(E_{108m}(\Q))\).
\end{enumerate}
\end{proposition}

\begin{proof}
Let \(\beta=Y+2d^3\omega\). By Lemma~\ref{lem:local}, \((\beta)\) is the
cube of an ideal \(\fa_P\), which is unique, and
\(N(\fa_P)^3=N\beta=X^3\) by \eqref{eq:factor}; in particular \(X>0\). No
rational prime \(q\) divides \(\fa_P\): otherwise \(q^3\) divides
\(\beta\), so \(q^3\mid Y\) and \(q^3\mid2d^3\), and \(q\) divides
\(\gcd(Y,d)\). Hence \(\fa_P=X\Z+(u+\omega)\Z\) with
\(u^2\equiv-m\pmod X\), and \(u\) is determined modulo \(X\) by
\(\fa_P\). Since \(\beta-2d^3(u+\omega)=Y-2d^3u\) lies in
\(\fa_P\cap\Z=X\Z\), we have \(2d^3u\equiv Y\pmod X\). If \(X\) is odd,
this congruence determines \(u\) modulo \(X\). If \(X\) is even, the
proof of Lemma~\ref{lem:local} shows that \(v_2(X)=1\); the first
congruence determines \(u\) modulo \(X/2\), and the second shows that
\(u\) is odd. This proves (1).

The map of (2) is the composite of \(\delta_{-4m}\) with the map
\(S(F)\to\Cl(F)[3]\) of \eqref{eq:SF}, which is an isomorphism because
the order of \(\OO_F^\times\) is prime to \(3\). So (2) follows from the
properties of \(\delta_{-4m}\).
\end{proof}

Under the correspondence between ideals and forms
\cite[Section~5.2]{Cohen}, the class of \(\fa_P\) or its inverse,
according to the orientation chosen, is the class of the form
\begin{equation}\label{eq:fP}
 f_P=\Bigl(X,\ 2u,\ \frac{u^2+m}{X}\Bigr)
\end{equation}
of discriminant \(-4m\).

We now take \(m\) as in \eqref{eq:D}. Let \(P_1,\dots,P_9\) be the first
nine of the \(18\) points listed for the curve \#5643 in \cite{ICARM};
the first eight are integral. Table~\ref{tab:points} gives these points
and the reduced forms of \(f_{P_1},\dots,f_{P_9}\). Each of them has the
shape \((X_i,b_i,c_i)\), where \(X_i\) is the numerator of \(x(P_i)\),
\(b_i\equiv2u\pmod{2X_i}\) and \(c_i=(b_i^2+D)/(4X_i)\).

\begin{table}[ht]
\centering
\footnotesize
\[
\begin{array}{c|rr|rr}
i & x(P_i) & y(P_i) & b_i & c_i\\ \hline
1 & 8162915944381 & 12869422621214378007 & 6067865680456 & 11585907164314479058600697 \\
2 & 9151252868222 & 19699656153903607766 & -7962943317862 & 10334627147078532647159497 \\
3 & 15093639769381 & 55320006312412878243 & -9772780581858 & 6265870112626516276558894 \\
4 & 16184890929622 & 62139715742645954334 & -4206253145318 & 5843399670281543444134757 \\
5 & 20207654354198 & 88732644802937807710 & -14187828486606 & 4680146674326631220268209 \\
6 & 24275217505822 & 118011656914353621366 & 17430680527278 & 3895939811830123062339877 \\
7 & 28651708182557 & 152126500237602721799 & -2223057312714 & 3300842857923191898392246 \\
8 & 47633119169782 & 328172445211044628926 & -25757417061326 & 1985483797203327497728481 \\
9 & 31346091608417/4 & 81171532865226985745/8 & 21297163423436 & 3017115738167811770924041 \\
\end{array}
\]
\caption{Nine points \(P_i\) of \(E_{-D}(\Q)\) from \cite{ICARM} and the
reduced forms \((X_i,b_i,c_i)\) of \(f_{P_i}\).}
\label{tab:points}
\end{table}

\begin{proposition}\label{prop:same}
The classes of \(f_{P_1},\dots,f_{P_9}\) have order \(3\) and generate a
subgroup \(H\cong(\Z/3\Z)^9\) of \(\Cl(K)\). The forms \(f_1,\dots,f_9\)
of Table~\ref{tab:cert} generate the same subgroup \(H\), and the classes
\([\fa_P]\) of the other nine points \(P\) listed for the curve \#5643 in
\cite{ICARM} lie in \(H\).
\end{proposition}

\begin{proof}
Statements (2) and (3) of the proof of Theorem~\ref{thm:main} hold for
the forms of Table~\ref{tab:points}, by the same computation. The reduced
form of each \(f_i\), and of \(f_P\) for each of the other nine points,
occurs among the \(3^9\) reduced forms of the elements of \(H\).
\end{proof}

\subsection{Consequences for the two fields and the two curves}

The leaderboard \cite{ICARM} lists \(18\) independent points on each of
\(E_{-D}\) and \(E_{27D}\). The determinant of the canonical height
pairing on each set of \(18\) points is approximately
\(4.56\cdot10^{21}\). Hence
\begin{equation}\label{eq:rank18}
 \rk E_{-D}(\Q)=\rk E_{27D}(\Q)\ge18.
\end{equation}
By Theorem~\ref{thm:descent}, \(r_3(K)+r_3(K')\ge17\), and
\eqref{eq:scholz} with \(d=3m\) gives \(r_3(K)\ge9\) and
\(r_3(K')\ge8\). This is the second proof mentioned in the introduction.

The function \texttt{quadclassunit} of PARI/GP \cite{PARI} computes the
class group of a quadratic field by a subexponential algorithm whose
output is correct under the generalized Riemann hypothesis. It returns
\begin{align}
 \Cl(K)&\cong\Z/104987389552116\Z\times(\Z/6\Z)^2\times(\Z/3\Z)^6,
 \label{eq:ClK}\\
 \Cl(K')&\cong\Z/12\Z\times(\Z/6\Z)^2\times(\Z/3\Z)^5,
 \label{eq:ClKp}
\end{align}
with class numbers
\(h(K)=2755289051405732304=2^4\cdot3^9\cdot61\cdot143425395563\) and
\(h(K')=104976=2^4\cdot3^8\). The \(3\)-Sylow subgroups are
\((\Z/3\Z)^9\) and \((\Z/3\Z)^8\).

\begin{proof}[Proof of Corollary~\ref{cor:grh}]
Under the generalized Riemann hypothesis, \eqref{eq:ClKp} holds, so
\(r_3(K')=8\). Then \(r_3(K)\le9\) by \eqref{eq:scholz}, and
\(r_3(K)=9\) by Theorem~\ref{thm:main}. Theorem~\ref{thm:descent} gives
\(\rk E_{-D}(\Q)\le1+9+8=18\), and \eqref{eq:rank18} gives equality.
\end{proof}

Under the same hypothesis, the inequalities in the proof of
Theorem~\ref{thm:descent} are equalities for \(E_{-D}\). So the group
\(H\) of Proposition~\ref{prop:same} is \(\Cl(K)[3]\), every class of
order \(3\) of \(K\) is of the form \([\fa_P]\) with \(P\in E_{-D}(\Q)\),
and \(\delta_{27D}\) maps \(E_{27D}(\Q)\) onto \(S(K')\).

\begin{remark}\label{rem:others}
Table~\ref{tab:others} lists the isogeny pairs of Mordell curves of rank
at least \(17\) in the database of \cite{ICARM} of 1~December 2026. For
each pair \(E_k\), \(E_{-27k}\) it gives the discriminant \(\Delta\) of
the imaginary one of the fields \(\Q(\sqrt{k})\), \(\Q(\sqrt{-3k})\), and
the \(3\)-ranks \(r_3^-\) of this field and \(r_3^+\) of its real mirror
field, computed with \texttt{quadclassunit}, hence under the generalized
Riemann hypothesis. The pair \#62, \#308 is the
curve of \cite[Section~4.2]{Elkies25}, where the values \(8\) and \(7\)
are stated; the other seven pairs were submitted by Li between 21 and
24~October 2026. The same computation for the \(895\) curves of
\(j\)-invariant \(0\) in the database gives no other imaginary quadratic
field of \(3\)-rank \(9\) or more, and no real quadratic field of
\(3\)-rank \(8\) or more other than the three of Table~\ref{tab:others}.

For the pair \#5352, \#5354 the lower bound \(8\) for the real field
holds unconditionally. The curve \#5352 is \(E_{16D'}\) with
\[
 D'=1526570759855988856806058560360692893
 =5303\cdot287869273968694862682643515059531,
\]
a product of two primes with \(D'\equiv1\pmod4\) and \(3\nmid D'\), and
\cite{ICARM} lists \(17\) independent points on it. By
\cite[Proposition~2]{Elkies25},
\(r_3(\Q(\sqrt{D'}))+r_3(\Q(\sqrt{-3D'}))\ge16\), and \eqref{eq:scholz}
gives \(r_3(\Q(\sqrt{D'}))\ge8\). So \(\Q(\sqrt{D'})\) is a second real
quadratic field of \(3\)-rank at least \(8\).
\end{remark}

\begin{table}[ht]
\centering
\small
\[
\begin{array}{l|c|r|cc}
\text{curves in \cite{ICARM}} & \text{rank}\ge & \Delta & r_3^- & r_3^+\\ \hline
\text{\#5641, \#5643} & 18 & -378299145286766059274522169812658966292 & 9 & 8 \\
\text{\#5352, \#5354} & 17 & -4579712279567966570418175681082078679 & 8 & 8 \\
\text{\#5353, \#5355} & 17 & -30377553694677003469731119676340967 & 8 & 8 \\
\text{\#62, \#308} & 17 & -908800736629952526116772283648363 & 8 & 7 \\
\text{\#5551, \#5552} & 17 & -106502429575655614294398235620147 & 7 & 7 \\
\text{\#5446, \#5448} & 17 & -23347689870568529188609760737524 & 6 & 6 \\
\text{\#5569, \#5570} & 17 & -9884529921859763590490670146067 & 6 & 6 \\
\text{\#5545, \#5546} & 17 & -284054011682482129304495145291 & 5 & 5 \\
\end{array}
\]
\caption{Mordell curves of rank at least \(17\) and the \(3\)-ranks of
their two quadratic fields, as computed by \texttt{quadclassunit}.}
\label{tab:others}
\end{table}

\section*{Acknowledgements}

This research made use of the Elliptic Curve Rank Leaderboard, maintained
by the Institute for Computer-Aided Reasoning in Mathematics (ICARM)
under NSF Grant DMS~2425401. The field \(K\) comes from the Mordell
curves of rank \(18\) found by Samuel Li.

\section*{Use of generative AI}

The results of this paper were obtained with an internal agent harness
using Claude Opus~5.5 and Claude Fable~5.2, which also drafted the
manuscript. The author takes full responsibility for the content.

\end{document}